\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amsthm,amssymb,booktabs}
\usepackage[hmargin=1.00in,vmargin=0.89in]{geometry}
\usepackage{graphicx,caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Detecting dissipation from the unordered range of a stopped Markov chain},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\one}{\mathbf1}\newcommand{\diag}{\operatorname{diag}}
\newcommand{\E}{\mathbb E}\newcommand{\Prb}{\mathbb P}\newcommand{\T}{^{\mathsf T}}
\newcommand{\tail}{\overline\Phi}
\title{Detecting dissipation from the unordered range\\of a stopped Markov chain}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}\maketitle
\begin{abstract}
Start a finite labelled Markov chain with positive off-diagonal rates in its unknown stationary law and stop it at an independent exponential time of known rate. Record the set of visited states if it contains at most two labels, and otherwise record overflow. From the population probabilities we construct a scalar that vanishes exactly under detailed balance. At zero the generator is unique. In a data neighborhood of each dense reversible law, all generators compatible with a given law of positive signal form a sphere parametrized by stationary circulation direction. In that neighborhood, for four or more states, the compatible entropy production rates fill a closed, possibly degenerate interval whose endpoint slopes we give with a quadratic remainder. We also derive the locally efficient test with unknown stationary masses. At one specified weak four-state alternative, no test of size at most five percent over the reversible null reaches 80 percent power with 830 million independent records. A prespecified test exceeds 80 percent power with 920 million. Both bounds use finite probability inequalities and outward-rounded certificates, not simulations.
\end{abstract}

\section{What can a list of visited states say about time reversal?}
A device accumulates the labels visited by a trajectory until a random clock rings. It reports, for example, state 2 only, states 2 and 4, or simply three or more. It does not say which of 2 and 4 was visited first, how long the process remained there, or when the clock rang. Reversing a stationary trajectory cannot be detected by such a device. Yet symmetry of the device does not imply that its readings can always be explained by a reversible model.

We obtain two different answers to the inverse problem. Detailed balance has an observable normal coordinate, zero exactly at equilibrium, at which point the generator itself is identified. In a data neighborhood of any dense reversible law, each fixed feasible law with positive signal permits \emph{every} stationary circulation direction. For four or more states these models attain every entropy production rate between their extrema, which may coincide. Where the extrema differ, even exact population data cannot tell the rates apart. The separate problem of estimating that law is costly when the normal displacement is small. At our four-state alternative, no level-five-percent test based on 830 million range records reaches 80 percent power. This is an absolute record cost for this channel, not a comparison with ordered paths.

The inverse at equilibrium uses singleton and pair killed resolvents. A positive matrix inverse squeezes every hypothetical stationary mass vector close to one observable vector near equilibrium. This excludes distant alternatives before local inversion is used. The same normal coordinate projects out the nuisance parameters in the statistical experiment. Finally, testing a specified weak alternative against even a single carefully chosen reversible competitor provides a finite lower bound on the required number of records.

Glover, Hansen and Rao reconstruct symmetric potential densities from singleton and two-point capacities \cite{ghr}; Glover and Rao use directional condenser charges in the nonsymmetric case \cite{glover}. Our probabilities in \eqref{obs} instead concern containment of a stopped path started in its own stationary law. Skinner and Dunkel already showed that time-symmetric observations can force a positive lower bound on dissipation \cite{skinner}. For this range channel we characterize the zero-signal generator and the whole near-equilibrium fiber. In a different experiment, fixed-duration torus diffusion records retain \emph{amounts} of occupation: their population moments determine the entropy production rate \cite{diffusion}. Our random-duration truncated range discards those amounts. Tests against a specified reversible chain using an ordered trajectory \cite{fried} likewise concern a different observation.

\section{The observation map}
Fix \(n\ge3\) labelled states, a row generator \(Q=(q_{ij})\) with every off-diagonal rate positive, and its stationary probability \(\pi\). Each independent record starts afresh in \(\pi\) and ends at an independent \({\rm Exp}(r)\) time with known \(r>0\). No numerical value of \(\pi\) is supplied. There are \(d+1\) categories, where \(m=\binom n2\) and \(d=n+m\). Write \(s_i\) for singleton probabilities, \(v_{ij}\) for probabilities of \emph{exactly} two given labels, and \(o=1-\sum_i s_i-\sum_{i<j}v_{ij}\) for overflow. An unknown stationary law is not an arbitrary initial distribution: every candidate must start in its own stationary law. All categories are positive. Figure~\ref{fig:channel} illustrates the coarsening. Pair containment probabilities are \(\phi_{ij}=s_i+s_j+v_{ij}\), not extra independent measurements.

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/channel.pdf}
\caption{Examples of single records. The chain starts in its unknown stationary law and stops at an independent exponential time of known rate. The labels on the left illustrate possible paths, not measured jump histories or durations. Only the category on the right is recorded.}\label{fig:channel}
\end{figure}

Orient each edge \(e=ij\) from the smaller to the larger label and write the two stationary fluxes as \(g_e+c_e=\pi_iq_{ij}\) and \(g_e-c_e=\pi_jq_{ji}\). Stationarity is precisely \(Jc=0\) for the oriented incidence matrix \(J\), with \(g_e>|c_e|\). Conversely these inequalities, \(Jc=0\), and positive \(\pi\) of unit mass define a unique generator. Its entropy production rate in nats per unit time for the resolved chain is
\begin{equation}\label{sigma}
 \sigma=\sum_e 2c_e\log\frac{g_e+c_e}{g_e-c_e}.
\end{equation}
The logarithm is natural; this is not the Shannon entropy of \(\pi\). The rate vanishes exactly at \(c=0\). Put \(b_i=r\pi_i+\sum_{e\ni i}g_e\). When the trajectory is killed on leaving a subset \(S\), the original escape rates remain in the diagonals of \(Q_{SS}\). Integrating the probability of survival on \(S\) against the exponential clock gives \(r\pi_S\T(rI-Q_{SS})^{-1}\one\). The singleton and pair resolvents therefore give
\begin{equation}\label{obs}
 s_i=\frac{r\pi_i^2}{b_i},\qquad
 \phi_e=\frac{r(\pi_i^2b_j+\pi_j^2b_i+2\pi_i\pi_jg_e)}
                    {b_i b_j-g_e^2+c_e^2}.
\end{equation}
In particular the category probabilities are unchanged by \(c\mapsto-c\), and a small circulation first contributes at quadratic order.

\section{An observable boundary of equilibrium}
For the observed variables define the unique positive root
\[
 \kappa_e=\frac{v_e}{s_i s_j(1+\sqrt{1+\phi_e v_e/(s_i s_j)})},
 \qquad \phi_e\kappa_e^2+2\kappa_e=v_e/(s_i s_j).
\]
Let \(M_{ii}=1/s_i,\ M_{ij}=-\kappa_{ij}\) for \(i\ne j\), and put
\[
 u=M^{-1}\one,\quad z=\one\T u,\quad \bar\pi=u/z,\quad \Psi=1/z-1 .
\]
All inverses in a population statement refer to physically compatible data unless an explicit neighborhood is specified.

\begin{theorem}\label{global}
For any physical law, \(M\) is positive definite with positive inverse entries, \(0<u\le\pi\) componentwise, and \(0<z\le1\). We have \(\sigma\ge4r\Psi\), and \(\Psi=0\) if and only if the generator is reversible. At \(\Psi=0\) the unique stationary competitor has \(\pi=u\) and \(q_{ij}=r\pi_j\kappa_{ij}\) for \(i\ne j\).
\end{theorem}
\begin{proof}
Let \(h_e=r\pi_i\pi_j\kappa_e\), \(A_e=r\pi_i\pi_j/\phi_e\), \(t_e=g_e-h_e\), \(\delta_i=\sum_{e\ni i}t_e\), and \(\Delta=\sum_i\delta_i\). Substitute \(b_i=r\pi_i^2/s_i\) in \eqref{obs}, and subtract the positive-root quadratic for \(\kappa_e\). This gives
\begin{equation}\label{edge}
 (g_e-h_e)(2A_e+g_e+h_e)=c_e^2.
\end{equation}
Thus \(t_e\ge0\), with equality precisely for \(c_e=0\). Also \(g_e^2-c_e^2=h_e^2-2A_e t_e\le h_e^2\).

With \(\Pi=\diag(\pi)\) and \(L_h\) the graph Laplacian of weights \(h_e\),
\[
 \Pi M\Pi=\diag(\pi_i+\delta_i/r)+L_h/r,\qquad
 (M\pi)_i=1+\delta_i/(r\pi_i).
\]
The first formula proves strict positive definiteness. Write \(\Pi M\Pi=D-K\) with \(D\) diagonal and \(K\ge0\) entrywise. Its positive row sums give \(\|D^{-1}K\|_\infty<1\); the Neumann series is nonnegative, and so is \(M^{-1}=\Pi(D-K)^{-1}\Pi\). Density gives strictly positive inverse entries. Applying \(M^{-1}\) to the second identity gives \(u\le\pi\); equality of the mass sums requires all \(\delta_i=0\), equivalently \(c=0\). The rates at \(z=1\) follow from \(g=h\). This argument also applies to competitors with a different stationary law.

For any two positive fluxes \(x,y\), \((x-y)\log(x/y)\ge4(\sqrt x-\sqrt y)^2\), by \(\log a\ge2(a-1)/(a+1)\) for \(a\ge1\). With \(x,y=g_e\pm c_e\), the contribution is at least \(8(g_e-\sqrt{g_e^2-c_e^2})\ge8t_e\). On summing, \(\sigma\ge4\Delta\). Finally \(M\bar\pi=\one/z\) and the preparations have equal mass, so
\begin{equation}\label{complete}
 \Delta/r=\pi\T M\pi-1=\Psi+(\pi-\bar\pi)\T M(\pi-\bar\pi).
\end{equation}
\end{proof}

The converse for \emph{arbitrary} categorical data is not built into Theorem~\ref{global}. Close to a dense reversible law the reversible image really is an identifiable hypersurface. Indeed the first \(d\) simplex coordinates map locally diffeomorphically to the entries of \(M\): the inverse uses \(s_i=1/M_{ii}\) and
\[
 v_e=\frac{\kappa_e^2(s_i+s_j)+2\kappa_e}{1/(s_i s_j)-\kappa_e^2}.
\]
The denominator is positive by the corresponding principal minor. For \(z=1\) the reconstructed \((u,h)\) are positive near the baseline and give the observed singleton and pair coordinates directly by \eqref{obs}; overflow follows by normalization. Also \(M\mapsto(1+t)M\) has nonzero \(\Psi\) derivative. Consequently the reversible parameter derivative has rank \(d-1\) and image \(\ker D\Psi\). One convenient local projection onto that hypersurface is
\begin{equation}\label{fit}
 M_{\rm fit}=zM,\qquad \bar g_e=r\bar\pi_i\bar\pi_j z\kappa_e.
\end{equation}
Its singleton and pair coordinates are precisely the original coordinates divided by \(z\). This construction is used only where the completed overflow probability is positive.

\section{The whole fiber, not just its tangent cone}
Let \(\ell=\dim\ker J=(n-1)(n-2)/2\) and \(B\) be an edge-by-\(\ell\) basis matrix. At a reversible parameter \(\theta=(\pi,g)\), evaluate \(A_e\) in its zero-current law. For \(j\in\ker J\) define
\[
 q_\theta(j)=\sum_e\frac{j_e^2}{r(A_e+g_e)},\qquad
 E_\theta(j)=4\sum_e\frac{j_e^2}{g_e}.
\]
Both are positive quadratic forms. Let \(\lambda_-(\theta),\lambda_+(\theta)\) denote the extrema of \(E_\theta(j)/q_\theta(j)\) on nonzero circulations.

In a source chart, a corank-one map with positive definite normal Hessian on its kernel has the standard definite-fold geometry \cite[Ch.~III, \S4, Thm.~4.5]{fold}. The proof below gives more: the sphere is parametrized by the actual stationary current direction, no distant physical branch is missed, and the entropy production rate has explicit endpoint slopes.

\begin{theorem}\label{fiber}
Every dense reversible baseline admits a simplex neighborhood in which a law is physically realizable if and only if \(\Psi\ge0\). If \(\Psi>0\), the entire physical fiber is diffeomorphic to \(S^{\ell-1}\), and reversal acts antipodally. For \(n\ge4\) its entropy production rates fill a compact interval, whose endpoints satisfy
\[
 \sigma_\pm(p)=\Psi(p)\lambda_\pm(\bar\pi,\bar g)+O(\Psi(p)^2).
\]
The remainder is uniform after shrinking the neighborhood. For \(n=3\) the fiber above positive \(\Psi\) is a reversal pair with exactly equal entropy production rates. At \(\Psi=0\) there is just the unique reversible model.
\end{theorem}
\begin{proof}
First exclude competitors which a local parameter chart might miss. The inequalities \(u\le\pi\) and \(\sum_i(\pi_i-u_i)=1-z\) give \(\|\pi-\bar\pi\|_1\le2(1-z)\le2\Psi\), since \(\bar\pi-u=(1-z)\bar\pi\). This holds for \emph{every} competitor. From \eqref{complete}, \(\Delta/r=\Psi+O(\Psi^2)\) uniformly. Each \(t_e\le\Delta/2\) and \(h_e-\bar g_e=r\kappa_e(\pi_i\pi_j-z\bar\pi_i\bar\pi_j)=O(\Psi)\). Hence \(g=\bar g+O(\Psi)\). The masses and activities stay uniformly positive and bounded near the baseline. By \eqref{edge} each \(c_e^2=O(\Psi)\). Conversely \(t_e\le Cc_e^2\) there, whence \(\Psi\le C'\|c\|^2\). No physical branch can escape to unbounded rates or zero directed flux.

Fix any unit circulation \(j\). Replace \(c_e^2\) in \eqref{obs} by \(\eta j_e^2\), allowing \(\eta\) to have either sign. This defines an analytic forward map \(F_j(\theta,\eta)\) near equilibrium, equal for \(\eta\ge0\) to the law of \(\sqrt\eta\,j\). At \(\eta=0\) its \(\theta\) derivative spans the reversible tangent space. To identify the remaining column, at fixed \(\theta\) take \(c=tj\). Equation~\eqref{edge} gives \(t_e=t^2j_e^2/[2(A_e+g_e)]+O(t^4)\), with \(A_e\) evaluated at \(t=0\) since the data are even and smooth. Since \(\bar\pi-\pi=O(t^2)\), \eqref{complete} yields
\begin{equation}\label{normal}
 \Psi(F_j(\theta,\eta))=\eta q_\theta(j)+O(\eta^2).
\end{equation}
The derivative extends to signed \(\eta\) by analyticity. Thus the new column is transverse and the square derivative is invertible. The inverse-function neighborhoods may be chosen uniformly in \(j\): on the compact unit sphere the inverse derivative norm has a common bound, and uniform continuity of derivatives gives a common contraction radius for the Newton map with frozen derivative. A smaller common data ball maps that radius inside itself, giving a unique smooth inverse \((\theta_j,\eta_j)\) there. Vanishing on \(\eta=0\) and \eqref{normal} factor \(\Psi(F_j)=\eta H_j\) with \(H_j>0\) uniformly. Consequently every direction has a physical realization precisely on the nonnegative side. For positive \(\Psi\) it has one positive magnitude. The squeeze already proved puts every competitor in the common chart. Reading off \(c/\|c\|\) inverts the smooth parametrization, and replacing \(j\) by \(-j\) leaves \((\theta_j,\eta_j)\) unchanged.

Expanding \eqref{sigma} gives \(\sigma=E_\theta(c)+O(\|c\|^4)\). Use \eqref{normal} and the squeeze to replace \(\theta\) by the moving observable fit \(\bar\theta=(\bar\pi,\bar g)\) in both quadratic terms at cost \(O(\Psi^2)\). The uniform positive lower bound of \(q_{\bar\theta}\) on unit vectors gives
\[
 \sigma/\Psi=E_{\bar\theta}(j)/q_{\bar\theta}(j)+O(\Psi).
\]
The extremal directions are feasible at this \emph{same} data point. Taking extrema proves both endpoint estimates. For \(n\ge4\) the parameter sphere is connected, so continuity attains every rate in between. The two isolated points for \(n=3\) have equal rates by reversal.
\end{proof}

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/fibers.pdf}
\caption{The local fiber at one fixed feasible law with $\Psi>0$, near a dense reversible baseline (Theorem~\ref{fiber}). The diagrams show direction spaces $S^0$ and $S^2$, not fitted rates. In four states the entropy image is a compact interval; it need not have positive length without further information. At $\Psi=0$ the fiber is a single reversible model in either case.}\label{fig:fibers}
\end{figure}

Figure~\ref{fig:fibers} compares the three- and four-state cases. If the two extremal generalized eigenvalues differ at the baseline, continuity and the uniform remainder give an interval of positive length at all sufficiently nearby irreversible laws. Conversely coincident eigenvalues guarantee only coincidence of the leading terms, not exact equality, except in the three-state reversal pair. This is an identification interval at fixed population data, not a confidence interval computed from random frequencies.

Pemmasani characterizes finite irreducible generators sharing the law of the full occupation-time vector at one fixed horizon under stationary starts: the ambiguities are whole-chain and memoryless-block reversals \cite[Thm.~A]{pemmasani}. Our singleton and pair containment probabilities are \(r\) times boundary values of the multivariate resolvent in \cite[Lem.~4.1(a)]{pemmasani}, with argument \(r\) on the chosen labels and tending to infinity elsewhere. We observe only these values at one known exponential rate \(r\) and discard the elapsed time.

\section{Finite population bounds for every competitor}\label{pop}
The unknown size of the neighborhood in Theorem~\ref{fiber} should not be used to certify a particular observation. The following bounds instead have a directly checkable sufficient condition. Write \(\epsilon=1-z\), \(H=\max_i 1/s_i-1/z\) and \(V=\Psi+\epsilon^2 H\). Theorem~\ref{global} implies the representation \(\pi=u+\epsilon w\), with \(w\) a probability vector when \(\epsilon>0\). The maximum of the convex quadratic \((w-\bar\pi)\T M(w-\bar\pi)\) on this simplex is its largest value at a vertex, namely \(H\). Thus
\begin{equation}\label{budget}
 \Psi\le\Delta/r\le V,\qquad
 \Delta/r=\sum_e\frac{c_e^2}{r(A_e+h_e+t_e/2)} .
\end{equation}
The second identity follows from \eqref{edge} and \(\Delta=2\sum_e t_e\). The unrestricted simplex bound is sharp as a quadratic bound; its maximizing vertex need not correspond to a physical generator.

To turn this budget into a two-sided entropy bound, fix a physical law. For \(e=ij\) let \(P^-_e=u_i u_j\) and let \(P^+_e\) equal \(u_i u_j+\epsilon\max(u_i,u_j)\) if \(\epsilon\le |u_i-u_j|\), and \((u_i+u_j+\epsilon)^2/4\) otherwise. These enclose \(\pi_i\pi_j\): maximize the product by dividing the extra mass between \(i,j\) as equally as their lower constraints permit. Set
\[
 K^\pm_e=r P^\pm_e(1/\phi_e+\kappa_e),\qquad
 G_e^-=rP_e^-\kappa_e,\qquad d_e=rV/2 .
\]
Then \(K_e^-\le A_e+h_e\le K_e^+\), \(G_e^-\le g_e\), and \(0\le t_e\le d_e\). An optional tightening exploits current conservation. Let \(b_e\T\) be row \(e\) of \(B\), and form
\begin{align*}
 q_e^-&=1/[r(K_e^++d_e/2)],&
 L_e&=b_e\T\bigl[B\T\diag(q^-)B\bigr]^{-1}b_e,\\
 C_e&=\min\{d_e(2K_e^++d_e),VL_e\},&
 d'_e&=\min\{d_e,C_e/(2K_e^-)\}.
\end{align*}
Indeed \eqref{edge} gives \(c_e^2\le d_e(2K_e^++d_e)\). Weighted Cauchy--Schwarz applied to \(c=Bw\) and \eqref{budget} gives \(c_e^2\le L_e V\). Thus the update preserves all competitors. Iterate finitely, then recompute \(q^-_e,C_e\) at the final \(d_e\). Put \(q_e^+=1/(rK^-_e)\), \(G^+_e=rP_e^+\kappa_e+d_e\) and \(R_e=C_e/(G_e^-)^2\). Shrinking near a dense reversible law drives all \(R_e\) to zero.

If every \(R_e<1\), set \(E_e^-=4/G^+_e\) and \(E_e^+=(4/G_e^-)[1+R_e/(3(1-R_e))]\). Select any positive \(\beta_-,\beta_+\) for which the following two forms are positive semidefinite:
\[
 B\T \diag(E^--\beta_-q^+)B,\qquad B\T\diag(\beta_+q^--E^+)B .
\]
Then for \emph{all} compatible generators
\begin{equation}\label{finitepop}
 \max(4r,\beta_-)\Psi\ \le\ \sigma\ \le\ \beta_+V .
\end{equation}
To verify the assertion, the series for a single edge in \eqref{sigma} is \(4c_e^2/g_e\) times \(\sum_{k\ge0}(c_e/g_e)^{2k}/(2k+1)\). The last factor belongs to \([1,1+R_e/(3(1-R_e))]\). Apply the two matrix inequalities to \(c=Bw\) and bound \(\Delta/r\) by \eqref{budget}. Failure of a sufficient matrix or margin test yields no inference, not evidence of incompatibility. If the extremal allowable \(\beta_\pm\) are taken, the weights above differ from their moving-fit values by \(O(\Psi)\): the mass-product envelopes differ by \(O(1-z)\), \(d_e=O(\Psi)\), and \(R_e=O(\Psi)\). The extremal quotients change by \(O(\Psi)\) because their denominators are uniformly positive on the unit circulation sphere. By Theorem~\ref{fiber}, \eqref{finitepop} then encloses both true extrema to \(O(\Psi^2)\) locally.

\section{The multinomial experiment}
Let \(\Phi\) be the standard normal distribution function and \(\tail=1-\Phi\) its upper tail. Write \(x=(s_i,v_e)\) and \(C_x=\diag(x)-xx\T\), the covariance of a \emph{single} vector of the first \(d\) category indicators. The omitted overflow category makes \(C_x\) positive definite. At a null point define \(a=\nabla_x\Psi\) and \(\tau^2=a\T C_xa\). Differentiation of the inverse gives
\[
 d\Psi=\bar\pi\T(dM)\bar\pi .
\]
The nonzero gradient found above implies \(\tau^2>0\). Let \(\hat x\) be the first \(d\) empirical frequencies with \(1/2\) added to each of the \(d+1\) counts and renormalized. Define \(T_N=\sqrt N\,\Psi(\hat x)/\hat\tau\) by substitution on the positive definite chart and set it to \(-\infty\) if the chart or positive-variance condition fails. This convention does not impose physicality of a frequency vector.

\begin{theorem}
Fix \(0<\alpha<1\), an interior reversible baseline \(\theta=(\pi,g)\), a circulation \(j\), and a bounded displacement \(h\) of the stationary masses and symmetric activities, with mass components summing to zero. At \(\theta_N=\theta+h/\sqrt N,\ c_N=j/N^{1/4}\), the test \(T_N>\Phi^{-1}(1-\alpha)\) has limiting power
\[
 \tail\bigl(\Phi^{-1}(1-\alpha)-q_\theta(j)/\tau\bigr).
\]
This is the local power envelope among tests whose asymptotic size is at most \(\alpha\) uniformly on a reversible neighborhood of the baseline. For fixed \(n,r\), the displayed convergence is uniform for baselines in compact subsets of the interior reversible parameter space and bounded \(h,j\). In particular the null level is asymptotic, not a uniform finite-sample guarantee.
\end{theorem}
\begin{proof}
The first \(d\) category probabilities expand as \(x_N=x_0+N^{-1/2}(Dh+b(j))+o(N^{-1/2})\), where \(D\) is the derivative along reversible parameters and \(b(j)\) the \(\eta\) derivative of \(F_j\) extended quadratically to any \(j\). Here \(a\T D=0\) and \(a\T b(j)=q_\theta(j)\) by \eqref{normal}. The scalar multinomial central limit theorem, a first-order Taylor expansion, and consistent studentization give the displayed power, with mean zero under the null. Uniformity follows from compact positive mass and variance bounds, bounded derivatives and the bounded-alphabet Berry--Esseen inequality. Smoothing changes proportions by \(O(1/N)\); failure to lie on the chart is exponentially unlikely.

For the converse use the Fisher inner product on the simplex tangent, or equivalently \(v\T C_x^{-1}w\) in the first \(d\) coordinates. The normal component of \(b(j)\) is \(b_*=(q_\theta(j)/\tau^2)C_xa\). As \({\rm im}(D)=\ker a\T\), a moving reversible null with displacement \(h_0/\sqrt N\) can be selected with \(Dh_0=Dh+b(j)-b_*\). The one-record difference to this null is \(N^{-1/2}b_*+o(N^{-1/2})\). Taylor expansion of the log likelihood on the finite positive alphabet gives a normal log likelihood ratio with variance \(I=b_*\T C_x^{-1}b_*=(q_\theta(j)/\tau)^2\) and means \(-I/2,I/2\) under null and alternative, respectively: the quadratic term contributes the mean and the linear centered term has the stated variance. The simple-pair Neyman--Pearson bound \cite{np} gives the claimed power since the test must control this moving null too. For \(j=0\) the distributions are null and the assertion reduces to level. This argument does not assert uniform most-powerfulness at finite sample size.
\end{proof}

\section{A finite record-cost certificate in four states}
Use \(r=7/5\), \(\pi=(1,2,3,4)/10\), and in lexicographic edge order on labels \(0,1,2,3\) set
\begin{equation}\label{target}
 g=(1/5,2/7,1/3,2/5,3/7,1/2),\qquad
 c=(1,-1,0,1,0,0)/80 .
\end{equation}
Write \(P\) for the resulting categorical law. At the corresponding zero-current baseline the two directions \((1,-1,0,1,0,0)\) and \((1,0,-1,0,1,0)\) give different exact \(E/q\) ratios,
\[
 \frac {1114079958506664864}{77410948840940125},\qquad
 \frac {34484064367296987872}{2517847444529508375}.
\]
These witness quotients are approximately 14.392 and 13.696, respectively; they are not claimed to be the extrema. Since they differ, Theorem~\ref{fiber} gives a nondegenerate entropy interval at every sufficiently nearby irreversible law. This local argument does not locate the particular \(P\) in the theorem's unspecified neighborhood; the testing bounds below use finite checks at \(P\) instead. A different question is how much replication is needed to reject equilibrium at \(P\) itself. The per-record signal-to-noise ratio \(\Psi(P)/\tau_0\) is only \(8.61\times10^{-5}\), where \(\tau_0\) is the target score standard deviation. This indicates the scale, not the finite bound. Let \(N_{80}\) be the smallest sample size permitting a randomized test of size at most \(0.05\) for \emph{every} reversible generator in this experiment, with power at least \(0.80\) at \(P\).

\begin{theorem}[A target-specific comparison]\label{cost}
For \eqref{target}, \(830{,}000{,}000<N_{80}\le920{,}000{,}000\).
\end{theorem}

\subsection{A computable lower bound on the power of a prespecified procedure}
We describe the finite confidence construction that achieves the upper bound on \(N_{80}\). All planning inputs including \(P\) and \(N\) are chosen \emph{before} sampling. The size guarantee does not require the true law to be \(P\). Fix \(\alpha=1/20\), nuisance error \(\delta=1/1000\), selector budget \(1/200\), \(d=10\). Use \(t=10,t_b=9\), which satisfy \(2de^{-t}\le\delta,\ 2de^{-t_b}\le1/200\). Write \(v(x)=x(1-x)\). Form the selector box \(B_0\) centered at the first \(d\) coordinates of \(P\), with half-widths
\[
 a_i=\sqrt{2v(P_i)t_b/N}+2t_b/(3N).
\]
Let \(b_i=\sqrt{2v_i^{\max}t/N}+2t/N\), where \(v_i^{\max}\) maximizes \(v\) on the \(i\)th selector interval, and enlarge each selector half-width to \(a_i+b_i\) to obtain the planning box \(\mathcal D\). All implemented radii round upward. In this subsection \(b_i\) denotes a box radius, not a generator escape flux. At the target, Bernstein's inequality and a union bound give \(\Prb_P(\hat x\notin B_0)\le2de^{-t_b}\). In Section 7, \(\hat x\) denotes \emph{unsmoothed} frequencies for the finite procedure.

For an arbitrary true law \(p\), the probability that \(\hat x\in B_0\) but some \(|p_i-\hat x_i|>b_i\) is at most \(\delta\). Indeed, by binomial Chernoff inversion the two-tail probability of \(D(\hat x_i\Vert p_i)>t/N\) is at most \(2e^{-t}\), where \(D\) is binary relative entropy. Writing \(l=|p_i-\hat x_i|\) and integrating its derivative in \(p_i\) gives \(D\ge l^2/[2(v(\hat x_i)+l)]\). Solving the quadratic gives \(l\le\sqrt{2v(\hat x_i)t/N}+2t/N\) whenever the entropy bound holds. Summing over coordinates proves the assertion without independence of the counts.

On \(\mathcal D\), bound \(|\partial_{ij}\Psi|\) by \(H_{ij}\), the standard deviation of the one-record linear score by \(\tau_D\), and its third absolute standardized moment by \(\rho_D\). The score at law \(p\) is \(\nabla\Psi(p)\T(X-p_{1:d})\) for one vector of category indicators \(X\). The bounds use all eleven masses, assigning gradient coordinate zero to overflow. Choose \(c_\alpha>0\) with \(\tail(c_\alpha)+\rho_D/(2\sqrt N)\le\alpha-\delta\). Define
\[
 R_b=\tfrac12\sum_{ij} b_i b_j H_{ij},\quad
 W=c_\alpha\tau_D/\sqrt N+R_b,\quad \eta=N^{-2}.
\]
If the planning box cannot certify positive probabilities, a valid inverse chart, positive variance, and a finite bound \eqref{finitepop}, return \([0,\infty)\) without rejecting. The implementation checks exact rational inputs first; malformed inputs are errors, not statistical outcomes. Return the same uninformative interval when the observed proportions lie outside \(B_0\). Otherwise evaluate \(\Psi(\hat x)\) within an outward interval of width at most \(\eta\), and subtract \(W\) from its lower endpoint. Let \([m_D,M_D]\) enclose \(\Psi\) throughout \(\mathcal D\), including its nonphysical points. Intersect the half-line above the resulting lower bound with \([0,\infty)\cap[m_D,M_D]\); if empty, return the fallback. For a remaining interval \([l,u']\), return the entropy interval
\[
 \bigl[\max(4r,\beta_-)\,l,\quad
 \beta_+\{u'+[u'/(1+u')]^2 H_D\}\bigr],
\]
where the two \(\beta\)'s and \(H_D\ge H\) are valid throughout the planning box on its physical side. Keep the rational lower product exact when deciding its sign. This is a one-sided signal construction; the upper endpoint need not estimate the upper entropy sharply.

For any fixed true \(p\), with failure probability at most \(\delta\), passing the selector implies \(p\) lies within the rectangle around \(\hat x\), hence in \(\mathcal D\). On that event the error of linearization at \(p\) is at most \(R_b\). The iid Berry--Esseen bound with constant \(1/2\) \cite{shev} applies to the score at the \emph{true} law, not conditionally at a fitted law. For a fixed law in the box this is an unconditional score-tail bound; for a law outside the box, the selector cannot pass on the rectangle-coverage event. The scalar error plus the normal tail costs no more than \(\alpha-\delta\). By \eqref{finitepop} the procedure covers all entropy values in the true population fiber with probability at least \(1-\alpha\). Reject when its lower endpoint is positive; the resulting size is at most \(\alpha\) on the composite null.

For power at \(P\), put \(R_a=\frac12\sum a_i a_jH_{ij}\), and let \(\tau_0,\rho_0\) be the score moments at that target. On \(B_0\) a positive lower endpoint is ensured if the linear score average exceeds \(W+R_a+\eta-\Psi(P)\). Indeed on this event \(\Psi(\hat x)>W+\eta\), so the computed scalar lower bound is positive and at most \(\Psi(\hat x)\le M_D\). Thus clipping cannot force the fallback. This does not require \(\hat x\) to have a physical realization. Subtracting the selector-failure probability and bounding the score tail gives
\begin{equation}\label{achieve}
 {\rm power}\ \ge\
 1-2de^{-t_b}-\tail\!\left(\frac{[\Psi(P)-W-R_a-\eta]\sqrt N}{\tau_0}\right)
 -\frac{\rho_0}{2\sqrt N}.
\end{equation}
The finite computation at \(N=920\) million certifies a lower bound \(0.8024157074\) rounded down. It uses the actual random selector and does not treat rounded expected counts as random evidence.

\subsection{A converse from one exact reversible law}
Let \(P_R\) be the categorical law obtained by \eqref{obs} with the same clock, no current, and the following integer masses and fluxes all divided by \(10^{18}\), in the order used in \eqref{target}:
\begin{align*}
10^{18}\pi_R={}&(99985759259795082,\ 199991222619020330,\\[-3pt]
 &\hspace{2em}299993903655653480,\ 400029114465531108),\\
10^{18}g_R={}&(199959047831933190,\ 285679590388519090,\\[-3pt]
 &\hspace{2em}333436339604487820,\ 399996428962098300,\\[-3pt]
 &\hspace{2em}428680529359553090,\ 500112550062090650).
\end{align*}
No optimality of this competitor is required. For one category \(y\) let \(L(y)=\log(P_y/P_{R,y})\). Denote its mean, standard deviation and third absolute standardized central moment under \(S\) by \(\mu_S,s_S,\gamma_S\). Let \(A=\{\sum_{i=1}^NL(Y_i)>h\}\). If \(P_R^N(A)\ge\alpha\), every size-\(\alpha\) randomized test \(f\) has \(\E_{P^N} f\le P^N(A)\). The integrand \((\exp(\sum L)-e^h)(f-\one_A)\) is nonpositive pointwise. Its integral under \(P_R^N\), together with \(\E_{P_R^N}f-P_R^N(A)\le0\), proves the inequality, including at atoms.

Choose \(c_R\) with \(\tail(c_R)\ge\alpha+\gamma_{P_R}/(2\sqrt N)\), and \(h\le N\mu_{P_R}+\sqrt N s_{P_R}c_R\). Two Berry--Esseen applications first guarantee \(P_R^N(A)\ge\alpha\), then give
\begin{equation}\label{np}
 {\rm power}\le \tail\bigl((h-N\mu_P)/(\sqrt N s_P)\bigr)
                  +\gamma_P/(2\sqrt N).
\end{equation}
At \(N=830\) million this gives the upper bound \(0.7983763537\), rounded up. Any test on fewer records could simply ignore the extras. Together with \eqref{achieve} this proves Theorem~\ref{cost}. At one billion records the same calculations give achieved power at least \(0.8331197362\) and maximum power at most \(0.8594834847\). The gap is less than \(0.026364\); there is no assertion that the chosen reversible competitor is least favorable.

\subsection{Numerical certificate and controls}
The two inequalities concern the \emph{same} alternative. Figure~\ref{fig:power} compares their directions: a floor below 80\% does not prove impossibility, nor does a ceiling above 80\% establish achievability. Table~\ref{tab} records conservative elementary bounds from the calculation. The tighter end numbers above use unrounded intermediates. The attached reproducibility source recomputes the rational certificates using the standard Python library; it does not generate a billion draws.

\par\medskip\noindent\begin{minipage}{\linewidth}\captionsetup{hypcap=false}
\centering\includegraphics[width=\linewidth]{figures/power-bounds.pdf}
\captionof{figure}{Finite power bounds at the single four-state alternative~\eqref{target}. The left panel bounds every test of level 5\% on the reversible null; the right panel bounds one procedure from below. Dashes mean no bound is shown. The dotted lines mark 80\%, not an estimated power curve. Percentage labels round outward.}\label{fig:power}
\end{minipage}\par\medskip

Here are implementation details relevant to certification. At each rational center compute the chart by enclosing \(\kappa,M^{-1},u,z\). A midpoint inverse corrected by a norm contraction bounds the family of inverse matrices, and the identities \(dM^{-1}=-M^{-1}(dM)M^{-1}\), \(d\Psi=\bar\pi\T(dM)\bar\pi\) bound derivatives and Hessians over the whole box. Interval matrix inequalities for \eqref{finitepop} use a cycle basis with three rounds of the tightening in Section~\ref{pop}. The logarithms in \eqref{np} use the odd-power series of \((x-1)/(x+1)\) with a geometric tail. Normal tails are bounded by the integrated Gaussian series with a tail bound and interval arithmetic for its constants. Interval calculations start on a 160-bit dyadic grid; the lower entropy product is retained as an exact rational, and evaluating the nonlinear empirical signal increases precision as necessary. Inside a certified box the inverse is nonsingular, so the point computation converges. Exact positive rational laws can be recomputed directly from the one- and two-label killed resolvents before likelihood moments are formed.

\par\medskip\noindent\begin{minipage}{\linewidth}\captionsetup{hypcap=false}
\centering\small
\begin{tabular}{@{}ll@{}}\toprule
920 million, achieved-power calculation & Certified bound\\\midrule
Target signal \(\Psi(P)\) & \(0.00047766856<\Psi(P)<0.00047766857\)\\
Target standard deviation \(\tau_0\) & \(5.54725<\tau_0<5.54726\)\\
Full-box standard deviation and Berry--Esseen error & \(<5.62247,\quad<0.00003708\)\\
Confidence width \(W\) and selector remainder \(R_a\) & \(<0.000314014,\quad<0.000006497\)\\
Maximum squared current-to-activity ratio in box & \(<0.82106\)\\
Selector failure, score tail, target normal error & \(<0.002469,\ <0.195083,\ <0.00003390\)\\\midrule
830 million, impossibility calculation & Certified bound\\\midrule
Null probability of strict likelihood event & \(>0.0500000001\)\\
Target Gaussian tail and normal error & \(<0.798341,\quad<0.00003569\)\\\bottomrule
\end{tabular}
\captionof{table}{Selected outward bounds. Both calculations use independent records from the same observation channel and evaluate power at the same target.}\label{tab}
\end{minipage}\par\medskip

The coverage claim concerns the \emph{true} law. The procedure does not require physical realizability of the empirical frequencies and does not permit sequential peeking. At 600 million records the planning box fails the current-margin check: the procedure returns \([0,\infty)\) and does not reject. Failure of this sufficient condition is not an impossibility bound. Conversely, the 830 million obstruction applies to this specific weak alternative and its impoverished observation channel. It is not a bound for a fully observed trajectory, a different alternative, a supplied stationary law, an uncontrolled initial distribution, or an active experiment.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}